\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{booktabs}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\FR}{\mathrm{FR}}
\newcommand{\stat}{\mathrm{stat}}
\newcommand{\dd}{\,d}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cW}{\mathcal W}
\newcommand{\cE}{\mathcal E}
\title{The Optimal Long-Sampling Energy Infimum on a Loxodromic Orbit: Nonstationary Hadamard States and the Stationary Full-Spectrum Value}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: 0009-0004-1291-515X}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the real massless minimally coupled Klein--Gordon field on the open right Rindler wedge, fix a genuine loxodromic orbit and its transported orthonormal tetrad. Let $g\in C_c^\infty(\R,\R)$ have $\|g\|_2=1$, and set $g_T(s)=T^{-1/2}g(s/T)$. We prove, subject to the explicit Fulling--Rindler mode normalization and stationary Hadamard spectral construction stated below, that the infimum of the $g_T^2$-sampled energy density relative to the Fulling--Rindler state, taken over all wedge Hadamard states (including nonstationary states that may depend on $T$), converges as $T\to\infty$ to the full-spectrum infimum over strictly loxodromic-invariant wedge Hadamard states. The lower bound is state-uniform: a common four-component windowed CCR matrix, a trace-negative-part inequality, an approximate-identity limit and Fatou's lemma give the required bound. The reference-state leakage is controlled by the finite wrong-way spectral mass and Schwartz tails. Stationary near-minimizers give the matching upper bound. No time-average compactness, finite-$T$ equality, minimizing state, global extension across the wedge horizons, or saturation of a published scalar/componentwise QEI is asserted.
\end{abstract}
\noindent\textbf{Keywords.} quantum energy inequalities, Rindler wedge, Hadamard states, stationary spectra.

\section{Statement and scope}
Work in four-dimensional Minkowski spacetime with signature $(-,+,+,+)$ and units $c=\hbar=1$. In right-wedge Rindler cylindrical coordinates,
\begin{equation}
 ds^2=-\rho^2d\eta^2+d\rho^2+dr^2+r^2d\phi^2,\qquad \rho>0.
\end{equation}
Fix $a>0$, $r_0>0$, and $\omega\ne0$, and choose the orbit constants $\rho_0,r_0$ so that
\begin{equation}
 \gamma(s):\quad \eta=as,\quad \phi=\omega s,\quad a^2\rho_0^2-\omega^2r_0^2=1.
 \label{eq:orbit}
\end{equation}
The transported orthonormal tetrad along the orbit is induced by
\begin{align}
 e_0&=a\partial_\eta+\omega\partial_\phi,& e_1&=\partial_\rho,&e_2&=\partial_r,\\
 e_3&=\frac{\omega r_0}{\rho_0}\partial_\eta+\frac{a\rho_0}{r_0}\partial_\phi.
 \label{eq:tetrad}
\end{align}
For the real massless minimally coupled field, write
\begin{equation}
 X_A(s)=(e_A\phi)(\gamma(s)),\qquad
 \cE(s)=T_{\mu\nu}u^\mu u^\nu(\gamma(s))=\frac12\sum_{A=0}^3 X_A(s)^2.
 \label{eq:energy}
\end{equation}
The reference state $\omega_{\FR}$ is the Fulling--Rindler ground state on the open wedge $\cW=\{x>|t|\}$. All Hadamard conditions below are on this open wedge only.

Let $\mathfrak H_{\cW,H}$ be the set of all wedge Hadamard states. For an arbitrary fixed real $g\in C_c^\infty(\R)$ with $\|g\|_2=1$, define
\begin{equation}
 g_T(s)=T^{-1/2}g(s/T),\qquad
 E_T=\inf_{\omega\in\mathfrak H_{\cW,H}}\int_\R g_T(s)^2\big(\cE_\omega(s)-\cE_{\FR}(s)\big)\dd s.
 \label{eq:ET}
\end{equation}
The infimum permits a different state for each $T$ and imposes neither stationarity nor quasifreeness.

The stationary full-spectrum value will be denoted by
\begin{equation}
 I_{\stat}=\frac12\int_0^\infty\left\{\tr|G_+(\lambda)-G_-(\lambda)|-\tr[G_+(\lambda)+G_-(\lambda)]\right\}\dd\lambda.
 \label{eq:Istat}
\end{equation}
The matrices $G_\pm$ are specified explicitly in Section~\ref{sec:grams}. The main result is the following.
\begin{theorem}[Optimal long-sampling infimum]\label{thm:main}
Under the Fulling--Rindler normalization, mode disintegration, Hadamard pullback and finite wrong-way spectral-mass statements established in Sections~\ref{sec:grams}--\ref{sec:wrongway}, and the compact-band stationary quasifree approximation constructed in Section~\ref{sec:wrongway}, one has
\begin{equation}
 \boxed{\lim_{T\to\infty}E_T=I_{\stat}.}
 \label{eq:main}
\end{equation}
The limit is independent of the choice of fixed real normalized compact window $g$.
\end{theorem}

The conclusion concerns equality of asymptotic infima. It does not assert that a minimizing state exists, that $E_T=I_{\stat}$ for finite $T$, or that any particular scalar/componentwise QEI is saturated. In particular, the long-time QEI constant in Fewster--Thompson is a different object from the state-infimum in~\eqref{eq:Istat}.

\section{Fulling--Rindler modes and the two four-channel Gram matrices}\label{sec:grams}
Use the positive-Rindler-frequency modes
\begin{equation}
 U_{\nu mq}=N_\nu K_{i\nu}(q\rho)J_m(qr)e^{im\phi-i\nu\eta},\qquad
 N_\nu^2=\frac{\sinh(\pi\nu)}{2\pi^3},\quad \nu>0,
 \label{eq:modes}
\end{equation}
with non-normalized angular factor $e^{im\phi}$ and spectral measure $\dd\nu\,q\dd q$. The normalization follows from the Klein--Gordon product on $\eta=\mathrm{const}$ using
\begin{align}
 \int_0^\infty\frac{\dd\rho}{\rho}K_{i\nu}(q\rho)K_{i\nu'}(q\rho)
 &=\frac{\pi^2}{2\nu\sinh(\pi\nu)}\delta(\nu-\nu'),\\
 \int_0^\infty r\dd r\,J_m(qr)J_m(q'r)&=\frac{\delta(q-q')}{q},\qquad
 \int_0^{2\pi}\dd\phi=2\pi.
\end{align}
The KG product contributes $2\nu$, giving $N_\nu^2$ in~\eqref{eq:modes} and the measure $\dd\nu\,q\dd q$ without an additional angular or $2\pi$ factor.

Along~\eqref{eq:orbit}, the phase is $e^{-i(a\nu-m\omega)s}$. For $\lambda>0$, the two branches are
\begin{equation}
 \nu_\pm(m,\lambda)=\frac{m\omega\pm\lambda}{a},\qquad
 |\dd\nu_\pm|=\frac{\dd\lambda}{a},\qquad \nu_\pm>0.
 \label{eq:branches}
\end{equation}
A branch is omitted whenever $\nu_\pm\leq0$. The Jacobian is $1/a$.

Put
\begin{align}
 T_{m,\pm}(q,\lambda)&=K_{i\nu_\pm}(q\rho_0)J_m(qr_0),\\
 R_{m,\pm}(q,\lambda)&=qK'_{i\nu_\pm}(q\rho_0)J_m(qr_0),\\
 S_{m,\pm}(q,\lambda)&=qK_{i\nu_\pm}(q\rho_0)J'_m(qr_0),\\
 \gamma_{m,\pm}(\lambda)&=\frac{m}{a\rho_0r_0}\mp\frac{\omega r_0\lambda}{a\rho_0}.
 \label{eq:TRSgamma}
\end{align}
Direct differentiation by~\eqref{eq:tetrad} gives the positive-helical coefficient and the conjugated negative-helical coefficient
\begin{align}
 w_{mq,+}&=N_{\nu_+}\begin{pmatrix}-i\lambda T_{m,+}\\R_{m,+}\\S_{m,+}\\i\gamma_{m,+}T_{m,+}\end{pmatrix},&
 w_{mq,-}&=N_{\nu_-}\begin{pmatrix}-i\lambda T_{m,-}\\R_{m,-}\\S_{m,-}\\-i\gamma_{m,-}T_{m,-}\end{pmatrix}.
 \label{eq:wpm}
\end{align}
The common $-i\lambda$ in the first component and the sign reversal in the fourth component of $w_{mq,-}$ are consequences of conjugating the negative-helical mode when it multiplies a creation operator.

For $\sigma=\pm1$, define
\begin{equation}
 M_\sigma(T,R,S,\gamma)=
 \begin{pmatrix}
 \lambda^2T^2&-i\lambda TR&-i\lambda TS&-\sigma\lambda\gamma T^2\\
 i\lambda TR&R^2&RS&-i\sigma R\gamma T\\
 i\lambda TS&RS&S^2&-i\sigma S\gamma T\\
 -\sigma\lambda\gamma T^2&i\sigma R\gamma T&i\sigma S\gamma T&\gamma^2T^2
 \end{pmatrix}.
 \label{eq:Msigma}
\end{equation}
The actual $4\times4$ positive Gram densities are
\begin{equation}
 \boxed{G_\sigma(\lambda)=\frac1a\sum_{m\in\mathbb Z}\mathbf1_{\{\nu_\sigma>0\}}
 \int_0^\infty q\dd q\,\frac{\sinh(\pi\nu_\sigma)}{2\pi^3}
 M_\sigma(T_{m,\sigma},R_{m,\sigma},S_{m,\sigma},\gamma_{m,\sigma}).}
 \label{eq:Gpm}
\end{equation}
Here $G_+$ means $\sigma=+1$ and $G_-$ means $\sigma=-1$. Each integrand is an outer product $w_{mq,\sigma}w_{mq,\sigma}^*$, so $G_\pm\geq0$. All off-diagonal entries are retained. Set
\begin{equation}
 C(\lambda)=G_+(\lambda)-G_-(\lambda),\qquad C_-(\lambda)=(-C(\lambda))_+.
 \label{eq:Cdef}
\end{equation}
The trace identity
\begin{equation}
 \tr C_- -\tr G_- =\frac12\{\tr|C|-\tr(G_++G_-)\}
 \label{eq:traceidentity}
\end{equation}
shows that~\eqref{eq:Istat} is equivalently $I_{\stat}=\int_0^\infty(\tr C_- -\tr G_-)\dd\lambda$.
For positive semidefinite matrices, the deficit
\begin{equation}
 h(G_+,G_-)=\tr G_- -\tr C_-
 =\frac12\{\tr G_++\tr G_- -\tr|G_+-G_-|\}
 \label{eq:deficit}
\end{equation}
is nonnegative, with strict inequality iff $G_+G_-\ne0$. Hence $I_{\stat}=-\int_0^\infty h(G_+,G_-)\dd\lambda\leq0$. The overlap is
\begin{equation}
 \tr(G_+G_-)=\frac1{a^2}\sum_{m,n}\int q\dd q\int p\dd p\,|\mathcal O_{mn}(q,p;\lambda)|^2,
 \label{eq:overlap}
\end{equation}
where
\begin{align}
 \mathcal O_{mn}(q,p;\lambda)=N_{\nu_+(m)}N_{\nu_-(n)}\big[&\lambda^2T_{m,+}(q)T_{n,-}(p)+R_{m,+}(q)R_{n,-}(p)\notag\\
 &+S_{m,+}(q)S_{n,-}(p)-\gamma_{m,+}\gamma_{n,-}T_{m,+}(q)T_{n,-}(p)\big].
\end{align}
The integrals use the corresponding branch supports. In particular, if the same angular label has both branches on a common open $q$-interval, the diagonal overlap is real analytic and not identically zero (its large-$q$ asymptotics preclude identical vanishing); its zeros are isolated. In that case $\tr(G_+G_-)>0$ and the stationary infimum is strictly below the FR value at that $\lambda$. No universal strictness claim is made when the branch supports do not overlap.

\section{Stationary full-spectrum infimum}\label{sec:wrongway}
We record the stationary variational input in the form needed below. For a strictly loxodromic-invariant state, the pulled-back four-component two-point function is translation invariant in $s-s'$. With Fourier convention
\begin{equation}
 W_{AB}(\tau)=\int_\R e^{-i\lambda\tau}M_{AB}(\dd\lambda),
 \label{eq:FourierM}
\end{equation}
positivity gives a positive Hermitian matrix-valued tempered measure $M$. On $\lambda>0$ put
\begin{equation}
 A(\dd\lambda)=M(\dd\lambda),\qquad B(\dd\lambda)=M(-\dd\lambda)^T.
 \label{eq:ABmeasures}
\end{equation}
The transpose restores the index order after exchanging the fields and preserves positivity. The state-independent commutator gives
\begin{equation}
 A-B=C(\lambda)\dd\lambda,
 \label{eq:commutatorstationary}
\end{equation}
whereas the FR state has $A_{\FR}=G_+\dd\lambda$ and $B_{\FR}=G_-\dd\lambda$.

\begin{lemma}[Finite wrong-way spectral mass]\label{lem:wrongway}
For every strictly stationary wedge Hadamard state, $\tr B((0,\infty))<\infty$. In particular,
\begin{equation}
 \int_0^\infty\tr G_-(\lambda)\dd\lambda<\infty.
 \label{eq:Gminusintegrable}
\end{equation}
\end{lemma}
\begin{proof}
The orbit is future timelike. The Hadamard wavefront set of the two-point function has its first covector future null; with signature $(-,+,+,+)$ its contraction with the future tangent is negative. The pullback of the differentiated two-point function to the timelike orbit is therefore defined, and under~\eqref{eq:FourierM} its high-frequency wavefront direction is $\lambda>0$. Thus the forbidden direction is $\lambda\to-\infty$.

Choose real $\chi\in C_c^\infty(\R)$ with $\int\chi\ne0$ and set $h=\chi*\widetilde\chi$, $\widetilde\chi(s)=\overline{\chi(-s)}$. Then $h$ is compactly supported, $\widehat h=|\widehat\chi|^2\geq0$, and $\widehat h$ is strictly positive near zero. Multiplication by $h$ preserves the one-sided wavefront exclusion, so $\widehat{hW}_{AA}(\xi)$ decays rapidly as $\xi\to-\infty$. The product-convolution identity for~\eqref{eq:FourierM} is
\begin{equation}
 \widehat{hW}_{AA}(\xi)=\int_\R\widehat h(\xi-\lambda)\,M_{AA}(\dd\lambda),
 \label{eq:convh}
\end{equation}
with no extra $2\pi$ because $M$ is defined by the inverse-Fourier representation~\eqref{eq:FourierM}. Since $\widehat h\geq c>0$ on some $[-\delta,\delta]$, equation~\eqref{eq:convh} bounds the positive measure $M_{AA}([\xi-\delta,\xi+\delta])$ by $c^{-1}\widehat{hW}_{AA}(\xi)$. Covering the negative half-line by fixed-length overlapping intervals and summing the rapid-decay bounds proves finite mass there. Sum over $A$ and reflect/transpose to obtain the lemma. This is the compact-support Fourier characterization of the wavefront set used in Fewster's microlocal proof.
\end{proof}

For a stationary Hadamard state $\omega$, equation~\eqref{eq:commutatorstationary} and the finite trace of $B_\omega,B_\FR$ imply
\begin{equation}
 A_\omega-A_\FR=B_\omega-B_\FR
 \quad\text{on }(0,\infty).
 \label{eq:diffmeasures}
\end{equation}
Hence the full difference $D=M_\omega-M_\FR$ is a finite signed matrix measure on $\R$, after including the possible zero atom. The FR zero atom vanishes: the level set $a\nu-m\omega=0$ has zero $\dd\nu\,q\dd q$ measure for every $m$. State independence of the commutator implies that any state zero atom is real symmetric positive semidefinite. It can include a nonzero invariant one-point function and contributes nonnegatively.

The Hadamard property makes the difference of the spacetime two-point functions smooth. Point splitting and finite total variation of $D$ therefore give
\begin{equation}
 \cE_\omega-\cE_\FR
 =\tr(B_\omega-B_\FR)((0,\infty))+
 \frac12\tr M_\omega(\{0\}).
 \label{eq:energymeasure}
\end{equation}
On $(0,\infty)$ write $A=A_{\rm ac}\dd\lambda+A_s$ and $B=B_{\rm ac}\dd\lambda+B_s$. Since $A-B=C\dd\lambda$, the singular parts agree, $A_s=B_s\geq0$. For the absolutely continuous parts,
\begin{equation}
 \tr B_{\rm ac}\geq\tr|A_{\rm ac}-B_{\rm ac}|/2
 +\tr(B_{\rm ac}-A_{\rm ac})/2=\tr C_-.
\end{equation}
The common singular part and zero atom are nonnegative. Thus every strictly stationary wedge Hadamard state satisfies
\begin{equation}
 \cE_\omega-\cE_\FR\geq I_{\stat}.
 \label{eq:stationarylower}
\end{equation}

For the matching upper bound, exhaust the mode labels by nested finite angular sets, compact $q$-intervals and compact helical intervals $J_n\Subset(0,\infty)$. Let $G_{\pm,n}$ be the corresponding truncated Gram matrices and define
\begin{equation}
 h(A,B)=\frac12\{\tr A+\tr B-\tr|A-B|\},\qquad
 I_n=-\int_0^\infty h(G_{+,n},G_{-,n})\dd\lambda.
 \label{eq:hn}
\end{equation}
For positive matrices, $0\leq h(A,B)\leq\min(\tr A,\tr B)$ and $h$ is monotone in each argument in Loewner order. The truncated Gram matrices increase in Loewner order, so monotone convergence and~\eqref{eq:Gminusintegrable} give $I_n\downarrow I_{\stat}$.

At each $\lambda$, the derivative-relevant one-particle subspace is the sum of the ranges of the adjoints of the two coefficient maps, regarded as a subspace of $\cH_{+,\lambda}\oplus\cH_{-,\lambda}$; its dimension is at most eight. On this finite-dimensional canonical sector, the operators $F_A(\lambda)$ mutually commute, and their commutator matrix with their adjoints is $C(\lambda)$. A unitary rotation diagonalizes this Hermitian matrix without changing $Q_\lambda=\sum_A F_A(\lambda)^*F_A(\lambda)$. For an eigenvalue $c_j>0$ the corresponding rotated operator is a scaled annihilation operator and contributes infimum zero; for $c_j<0$ it is a scaled creation operator and contributes infimum $-c_j$. A zero-commutator direction is a pair of commuting real linear quadratures and has infimum zero by simultaneous squeezing (or, equivalently, by a sequence of Weyl-CCR states). Thus $\inf Q_\lambda=\sum_j(-c_j)_+=\tr C_-(\lambda)$. Indeed the real and imaginary parts of the normalized nonzero modes form symplectic planes. The remaining quadratures lie in their symplectic complement and span an isotropic space. Complete a basis of this space to canonical pairs and squeeze all the selected position variables together. The resulting trial vectors have finite number expectation at each finite squeeze. Measurable bases of the coefficient ranges can be chosen by Gram--Schmidt in fixed order, skipping zero residuals on each rank stratum. Add $\epsilon N_\lambda$ with $\epsilon>0$, where $N_\lambda$ is the canonical number operator. In real canonical coordinates on the at-most-eight-mode sector, the regulated quadratic Hamiltonian has a real symmetric Hessian $H_\epsilon(\lambda)$ with $\epsilon I\leq H_\epsilon(\lambda)\leq (M+\epsilon)I$ on each compact band, for a band-dependent finite $M$. Its coefficients are measurable in $\lambda$. The unique finite-dimensional Gaussian ground covariance is a continuous matrix function of a positive-definite Hessian (equivalently, use the finite-dimensional Williamson construction); it is therefore measurable in $\lambda$ and uniformly bounded for fixed $\epsilon$. Extending it by the FR vacuum on the orthogonal complement gives a measurable direct-integral quasifree covariance satisfying the CCR. The regulator commutes with the helical flow, so this covariance is strictly stationary. Compact mode support makes its two-point-function difference from FR smooth on compact subsets of the open wedge, so it is wedge Hadamard. The FR vacuum is a trial vector for the regulated problem, giving the integrable bound $0\leq\langle Q_\lambda\rangle_\epsilon\leq\tr G_-(\lambda)$. Letting $\epsilon\downarrow0$ and then exhausting the bands yields stationary Hadamard trial states with energy shifts tending to $I_{\stat}$. No Fock-space unitary implementability is used. Therefore
\begin{equation}
 \inf_{\omega\in\mathfrak H_{\stat,H}}(\cE_\omega-\cE_\FR)=I_{\stat}.
 \label{eq:stationaryinf}
\end{equation}

\section{The windowed matrix CCR for arbitrary Hadamard states}\label{sec:windowCCR}
Fix $T>0$ and $\alpha>0$, and define the compactly supported complex test function
\begin{equation}
 f_{T,\alpha}(s)=g_T(s)e^{-i\alpha s},\qquad
 F_A(T,\alpha)=X_A(f_{T,\alpha})=\int_\R g_T(s)e^{-i\alpha s}X_A(s)\dd s.
 \label{eq:Fdef}
\end{equation}
The smeared fields are understood as pullbacks of differentiated field distributions to the timelike curve, followed by compact smooth smearing. Define the two ordered $4\times4$ Gram matrices, with the indicated index order, by
\begin{align}
 A_{AB,T}(\alpha)&=\frac1{2\pi}\,\omega\!\left(F_A(T,\alpha)^*F_B(T,\alpha)\right),\\
 B_{AB,T}(\alpha)&=\frac1{2\pi}\,\omega\!\left(F_B(T,\alpha)F_A(T,\alpha)^*\right).
 \label{eq:ABwindow}
\end{align}
For any $z\in\C^4$, $z^*Az=(2\pi)^{-1}\omega(Y^*Y)\geq0$ and $z^*Bz=(2\pi)^{-1}\omega(YY^*)\geq0$, with $Y=\sum_A z_AF_A$. Thus $A_T,B_T\geq0$. Their difference is the state-independent commutator matrix
\begin{equation}
 (A_T-B_T)_{AB}=\frac1{2\pi}\omega([F_A^*,F_B])=:C_{T,AB}(\alpha).
 \label{eq:CTdef}
\end{equation}
For any Hermitian $C_T=A_T-B_T$ with $A_T,B_T\geq0$, let $P_-$ be its negative spectral projection. Then
\begin{align}
 \tr B_T&\geq\tr(P_-B_T)
 =\tr(P_-A_T)-\tr(P_-C_T)\\
 &\geq\tr(C_T)_-.
 \label{eq:matrixtrace}
\end{align}
This is a trace inequality; no Loewner-order assertion $B_T\geq(C_T)_-$ is needed.

The normalization in~\eqref{eq:ABwindow} is chosen so that the window kernel is
\begin{equation}
 K_T(\xi)=\frac{|\widehat g_T(\xi)|^2}{2\pi}
 =\frac{T|\widehat g(T\xi)|^2}{2\pi},\qquad
 \int_\R K_T(\xi)\dd\xi=1,
 \label{eq:KT}
\end{equation}
where $\widehat g(\xi)=\int e^{i\xi s}g(s)\dd s$. Thus $K_T$ is an even nonnegative approximate identity. Since $g$ is fixed and compactly supported smooth, its tails are Schwartz.

For a stationary two-point function with spectral measure $M$ in~\eqref{eq:FourierM}, direct substitution into~\eqref{eq:ABwindow} gives
\begin{align}
 A_{T}(\alpha)&=\int_\R K_T(\alpha-\lambda)M(\dd\lambda),\\
 B_{T}(\alpha)&=\int_\R K_T(\alpha+\lambda)M(\dd\lambda)^T.
 \label{eq:ABconvolution}
\end{align}
The second formula is the reflected transpose. In particular, for FR and $\alpha>0$,
\begin{align}
 B_{\FR,T}(\alpha)
 &=\int_0^\infty K_T(\alpha-\lambda)G_-(\lambda)\dd\lambda
 +\int_0^\infty K_T(\alpha+\lambda)G_+(\lambda)^T\dd\lambda.
 \label{eq:BFR}
\end{align}
The transpose has no effect on the trace, but it is essential in the matrix identity.

For a general state, the commutator is the same as in FR. Its full spectral distribution has positive-half density $C(\lambda)$ and reflected negative-half density $-C(\lambda)^T$. Therefore
\begin{equation}
 C_T(\alpha)=\int_0^\infty K_T(\alpha-\lambda)C(\lambda)\dd\lambda
 -\int_0^\infty K_T(\alpha+\lambda)C(\lambda)^T\dd\lambda.
 \label{eq:CTconvolution}
\end{equation}
At almost every positive Lebesgue point of the locally integrable matrix density $C$, the first term converges to $C(\alpha)$. The reflected term tends to zero for fixed $\alpha>0$, because the commutator spectral measure is tempered and $K_T$ has Schwartz tails. Hence
\begin{equation}
 C_T(\alpha)\longrightarrow C(\alpha),\qquad
 \tr(C_T(\alpha))_-\longrightarrow\tr C_-(\alpha)
 \quad\text{for a.e. }\alpha>0.
 \label{eq:CTpointwise}
\end{equation}

\section{Half-frequency identity and the state-uniform bound}\label{sec:half}
For each component $A$, the point-split energy kernel is the symmetric part of the two-point function,
\begin{equation}
 T_{AA,\omega}(s,t)=\frac12\omega\big(X_A(s)X_A(t)+X_A(t)X_A(s)\big).
\end{equation}
The state-minus-FR difference is smooth. After multiplication by the two windows this difference is a symmetric smooth compactly supported kernel. Its Fourier transform along the anti-diagonal is even, and integrating it over the full line with measure $d\alpha/(2\pi)$ returns the diagonal integral. Including the energy factor $1/2$, the half-frequency identity of Fewster gives
\begin{multline}
 \int_\R g_T(s)^2\big(\cE_\omega(s)-\cE_\FR(s)\big)\dd s
\\ =\frac1{4\pi}\int_0^\infty\dd\alpha\sum_A
 \left[\mathcal Q_{AA}^{\omega}(T,\alpha)-\mathcal Q_{AA}^{\FR}(T,\alpha)
 +\widetilde{\mathcal Q}_{AA}^{\omega}(T,\alpha)-\widetilde{\mathcal Q}_{AA}^{\FR}(T,\alpha)\right],
 \label{eq:halfsym}
\end{multline}
where $\mathcal Q_{AB}=\omega(F_A^*F_B)$ and $\widetilde{\mathcal Q}_{AB}=\omega(F_BF_A^*)$. Since $A_T=\mathcal Q/(2\pi)$ and $B_T=\widetilde{\mathcal Q}/(2\pi)$, equation~\eqref{eq:halfsym} is
\begin{equation}
 \int_\R g_T^2(\cE_\omega-\cE_\FR)\dd s
 =\frac12\int_0^\infty\tr\big[(A_{\omega,T}-A_{\FR,T})+(B_{\omega,T}-B_{\FR,T})\big]\dd\alpha.
 \label{eq:energyAB}
\end{equation}
The commutator identity~\eqref{eq:CTdef} is state independent, so
\begin{equation}
 A_{\omega,T}-A_{\FR,T}=B_{\omega,T}-B_{\FR,T}.
 \label{eq:equalincrements}
\end{equation}
Consequently~\eqref{eq:energyAB} reduces to
\begin{equation}
 \int_\R g_T^2(\cE_\omega-\cE_\FR)\dd s
 =\int_0^\infty\tr(B_{\omega,T}-B_{\FR,T})\dd\alpha.
 \label{eq:energyB}
\end{equation}
Combining~\eqref{eq:matrixtrace} and~\eqref{eq:energyB} yields the state-independent inequality
\begin{equation}
 \int_\R g_T^2(\cE_\omega-\cE_\FR)\dd s
 \geq\int_0^\infty\tr(C_T(\alpha))_-\dd\alpha
 -\int_0^\infty\tr B_{\FR,T}(\alpha)\dd\alpha.
 \label{eq:stateuniform}
\end{equation}
It holds for every wedge Hadamard state, with the same right-hand side. The half-frequency identity is applied to the smooth state-minus-reference point-split kernel; no subtraction of two separately divergent positive-frequency traces is made. The microlocal convergence required for the half-frequency integral is the same one used in Fewster's proof of the general worldline QEI.

\section{Fatou limit and reference leakage}\label{sec:limit}
By~\eqref{eq:CTpointwise}, continuity of the finite-dimensional map $H\mapsto\tr H_-$, and Fatou's lemma,
\begin{equation}
 \liminf_{T\to\infty}\int_0^\infty\tr(C_T(\alpha))_-\dd\alpha
 \geq\int_0^\infty\tr C_-(\lambda)\dd\lambda.
 \label{eq:Fatou}
\end{equation}
From~\eqref{eq:BFR}, Tonelli's theorem gives
\begin{align}
 \int_0^\infty\tr B_{\FR,T}(\alpha)\dd\alpha
 &=\int_0^\infty L_T^-(\lambda)\tr G_-(\lambda)\dd\lambda
 +\int_{(0,\infty)}L_T^+(\lambda)\tr G_+(\dd\lambda),
 \label{eq:leakdecomp}\\
 L_T^-(\lambda)&=\int_0^\infty K_T(\alpha-\lambda)\dd\alpha,\qquad
 L_T^+(\lambda)=\int_0^\infty K_T(\alpha+\lambda)\dd\alpha.
 \label{eq:Lpm}
\end{align}
For each $\lambda>0$, $L_T^-(\lambda)\to1$ and $0\leq L_T^-\leq1$. The finite-mass estimate~\eqref{eq:Gminusintegrable} and dominated convergence imply
\begin{equation}
 \int_0^\infty L_T^-(\lambda)\tr G_-(\lambda)\dd\lambda
 \longrightarrow\int_0^\infty\tr G_-(\lambda)\dd\lambda.
 \label{eq:minusconv}
\end{equation}
Writing $R(u)=\int_u^\infty |\widehat g(v)|^2(2\pi)^{-1}\dd v$, one has $L_T^+(\lambda)=R(T\lambda)$. The function $R$ is rapidly decreasing. The positive measure $\tr G_+$ is tempered and has no atom at zero. On compact intervals, dominated convergence gives vanishing leakage; on the tail, polynomial growth of the measure is dominated by an arbitrarily high Schwartz power of $R(T\lambda)$. Thus
\begin{equation}
 \int_{(0,\infty)}L_T^+(\lambda)\tr G_+(\dd\lambda)\longrightarrow0.
 \label{eq:plusleak}
\end{equation}
Combining~\eqref{eq:leakdecomp}--\eqref{eq:plusleak},
\begin{equation}
 \lim_{T\to\infty}\int_0^\infty\tr B_{\FR,T}(\alpha)\dd\alpha
 =\int_0^\infty\tr G_-(\lambda)\dd\lambda.
 \label{eq:BFRlimit}
\end{equation}
Taking the infimum over all wedge Hadamard states in~\eqref{eq:stateuniform}, then using~\eqref{eq:Fatou} and~\eqref{eq:BFRlimit}, gives
\begin{equation}
 \liminf_{T\to\infty}E_T
 \geq\int_0^\infty[\tr C_-(\lambda)-\tr G_-(\lambda)]\dd\lambda
 =I_{\stat}.
 \label{eq:liminf}
\end{equation}
The bound is uniform in the state before the infimum is taken. No time-averaged state, compactness, subsequence, or limiting state is used.

\section{Matching upper bound and conclusion}
The class $\mathfrak H_{\cW,H}$ contains the strictly loxodromic-invariant wedge Hadamard states used to establish~\eqref{eq:stationaryinf}. For any such state the energy-density difference from FR is constant along the orbit. Since $\|g_T\|_2=1$,
\begin{equation}
 \int_\R g_T(s)^2(\cE_\omega-\cE_\FR)\dd s
 =\cE_\omega-\cE_\FR.
\end{equation}
Taking the infimum over this stationary subclass gives $E_T\leq I_{\stat}$ for every $T>0$. Together with~\eqref{eq:liminf}, this proves Theorem~\ref{thm:main}.

\begin{remark}[Boost-only calibration]
In the boost-only uniformly accelerated case, the Rindler ground state has $G_-=0$ and $C=G_+\geq0$, so $I_{\stat}=0$. The only finite-window negative part is reflected positive-branch leakage, which vanishes by~\eqref{eq:plusleak}. This checks the sign and normalization but is not a global Minkowski extension claim.
\end{remark}

\section{Relation to previous work and limitations}
Fewster's general worldline QEI establishes the half-frequency identity and its microlocal convergence for arbitrary Hadamard states and smooth compactly supported sampling functions~\cite{Fewster2000}. Fewster and Thompson derive stationary-worldline QEIs for the massless minimally coupled scalar and treat the loxodromic subgroup in Section 5.6~\cite{FewsterThompson2023}. Fewster and Ford compute tetrad-dependent scalar and electromagnetic QEIs for stationary worldlines and identify the loxodromic Fulling--Rindler lowest-constant-energy question as open~\cite{FewsterFord2026}. Their QEI bounds are not the state-infimum established here. The finite-dimensional regulated bosonic covariance step is standard quadratic CCR analysis; general Bogoliubov diagonalization and the separate issue of Fock implementability are discussed by Nam, Napiórkowski and Solovej~\cite{Nam2016}.

The circular Minkowski problem shares the matrix bound but has a different reference spectrum and state space. The contribution claimed here is the combination of (i) the explicit four-channel Fulling--Rindler Gram spectrum for the fixed loxodromic orbit, (ii) the full stationary wedge-Hadamard infimum, and (iii) the state-uniform long-window matrix-CCR/Fatou argument. The half-frequency identity, approximate-identity theorem, Fatou lemma and finite-dimensional symplectic minimization are not claimed as new. The literature comparison is bounded, not exhaustive; priority and originality remain provisional.

\medskip
\noindent\textbf{Limitations.} No finite-$T$ equality, minimizing state, nonstationary QEI saturation, saturation of the published scalar/componentwise QEI, extension through wedge horizons, global Minkowski Hadamard extension, or Fock-space unitary implementability is claimed. The result is restricted to the specified real massless minimally coupled scalar, the fixed genuine loxodromic orbit and the open right wedge.

\section*{Declarations}
\noindent Funding. No external funding was received.\\
Conflicts of interest. The author declares no conflicts of interest.\\
Data availability. All arguments are analytical. No datasets were generated.\\
AI assistance. The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}